\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Robust classical-memory exclusion in a thermal qubit collision experiment}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{Public research manuscript \textendash{} Revision 3}
\begin{document}
\maketitle
\begin{abstract}
Two equal-gap qubits undergo two identical excitation-preserving
partial swaps. An intermediate measurement discards the system
qubit and independently reprepares it in the Gibbs state, while the
environment qubit is retained. Fixed Pauli preparation and readout
settings yield a conditional contrast of rank three; any comparator
with at most three persistent classical states has contrast rank at
most two, even with access to the selected middle flag. The full
joint recorded distributions separate by at least \(1/64\) in
maximum preparation- and readout-stratified total variation. A
two-axis version excludes a classical bit by \(3\sqrt{10}/256\).
Both witnesses admit comparators matching the stipulated middle and
terminal marginals. In fact the unnormalized flag map excludes
every classical memory size in the trusted fixed-instrument model:
a negative partial-transpose witness yields a uniform separation
of at least \(0.01986\) in the same joint metric. For a known independent flip of the middle flag, we determine the
exact classical-compatibility threshold
\((207-6\sqrt{139})/290\), with an explicit physical classical match
at equality. A fixed hard trial
count grows as the inverse square of the distance below threshold.
No setting leak,
hardware performance or general process-class claim is implied.
\end{abstract}

\section{Physical experiment and comparison}

A causal break replaces the probed system while permitting an
environment to carry forward dependence on the past
\cite{pollock}. Multi-time process hierarchies distinguish what can be
represented with classical memory \cite{taranto}, and temporal data
can witness environment or memory dimension \cite{dimension,beyer}.
We give a fixed thermal realization and explicit distributional margin
against a dimension-limited classical comparator. Matching the
specified marginal observations does not constrain all temporal
dependence, and a dimension witness need not exclude a larger
classical model. Beyer et al. demonstrate a three-time hierarchy using un-intervened dynamical channel snapshots, with a classical explanation for each pair. In contrast, the present protocol fixes an actual intermediate causal break and calibrated recorded-flag flip, and resolves the exact compatibility threshold for its common first instrument. Matching the specified marginals here is not a claim of pairwise channel compatibility in their sense.

The computational basis labels energy \(0,\Delta\) for system \(S\) and
retained environment \(E\), with common \(\Delta>0\) and
\(\beta\Delta=\log3\). Write \(\tau=\mathrm{diag}(3/4,1/4)\), \(p=3/4\),
\(q=1/4\). Initially the environment is \(\tau\), independently of every
classical setting. Both collisions use \(U=(I-iW)/\sqrt2\), where
\(W\) exchanges the qubits. This unitary commutes with total energy and
preserves \(\tau\otimes\tau\).

Prepare \(S\) in \(\rho_{i,a}=\tau+a\sigma_i/4\), where
\(i\in\{X,Y,Z\}\), \(a\in\{-1,+1\}\), \(a\) is a fair recorded sign,
and the Pauli convention is \(Y_{01}=-i\). All preparations are positive;
one \(Z\) preparation is pure and their sign average for each axis is
\(\tau\). After the first collision measure \(S\) in its energy basis
and keep result \(M=m\), discard \(S\), and independently introduce a
fresh \(\tau\). The recorded flag is not fed to the quantum collision.
After the second collision measure \(\sigma_j\) on \(S\), with outcome
\(B=\pm1\). Both setting labels are chosen without access by the
retained system, and the terminal label selects only the measurement.
The witness uses the predeclared branch \(m=0\) but compares full
joint data; no experimental reweighting by a comparator's branch
frequency is assumed.

The comparator retains a diagonal memory with at most \(k\) internal
values, initialized independently of the input. At the first collision
it may implement arbitrary quantum subchannels from each memory value
to each next label, summing to a trace-preserving map when the latter
label is discarded. The middle measurement and fresh replacement are
the same. At the second collision the comparator may use arbitrary
fixed conditional quantum channels on the replacement qubit and
memory, with optional access to \(m\), but with no other retained
register, shared persistent seed, preparation-setting leakage, or
previous system degrees of freedom. Its final qubit is measured by
the same \(\sigma_j\). This class includes, but is not restricted to,
time-homogeneous thermal classical-memory instruments.

\begin{theorem}
For the three-axis experiment, every comparator with \(k\le3\) obeys
\[
 \delta=\max_{i,a,j}\tfrac12\sum_{m,b}
 |P_{\rm Q}(m,b\mid i,a,j)-P_{\rm C}(m,b\mid i,a,j)|\ge1/64 .
 \tag{1}
\]
For the experiment restricted to \(i,j\in\{X,Y\}\), the same metric
obeys \(\delta\ge3\sqrt{10}/256\) for \(k\le2\).
These are certified lower bounds, not optimal distances.
\end{theorem}

\section{Conditional data of the two swaps}

The retained environment block immediately after the first measurement
is \(L_m=\langle m|U(\rho_{i,a}\otimes\tau)U^\dagger|m\rangle\).
It has weight \(g_m=\Tr L_m\). The actual final conditional state is
\(\omega_m=\Tr_E[U(\tau\otimes L_m)U^\dagger]/g_m\).
The joint law is
\[
 P_{\rm Q}(m,b\mid i,a,j)=g_m[1+b\,\Tr(\sigma_j\omega_m)]/2 .
\]
For direct evaluation, let \(r_{uv}\) be input state entries, and
\(t_m=\tau_{mm}\). The block is
\[
 L_m=\tfrac12\left[r_{mm}\tau+t_m\rho
   +i\sum_{e,e'}(\rho_{me'}\,t_e\delta_{em}
      -\rho_{em}\,t_{e'}\delta_{e'm})|e\rangle\langle e'|\right].
\]
This follows from
\(U(\rho\otimes\tau)U^\dagger=
[\rho\otimes\tau+\tau\otimes\rho+
 i((\rho\otimes\tau)W-W(\rho\otimes\tau))]/2\).
The reduced second-swap channel from the environment state \(\eta\)
to the final system is \((\tau+\eta+i[\tau,\eta])/2\).
Equivalently both expressions follow by multiplying the same explicit
four-dimensional matrix for \(U\). For the branch \(m=0\) this gives:
\[
\begin{array}{c|cccc}
\text{input}&g_0&\Tr(X\omega_0)&\Tr(Y\omega_0)&\Tr(Z\omega_0)\\
\hline
X,a&3/4&a/16&-3a/16&1/2\\
Y,a&3/4&3a/16&a/16&1/2\\
Z,+&7/8&0&0&17/28\\
Z,-&5/8&0&0&7/20
\end{array}
\]
In particular, conditioning on \(M=0\) does not leave the sign fair
for the \(Z\) setting. Construct each contrast row by separately
normalizing both branches and then taking the half-difference of the
binary means:
\[
 D_{\rm Q}=\begin{pmatrix}
 1/16&-3/16&0\\3/16&1/16&0\\0&0&9/70
 \end{pmatrix}.
 \tag{2}
\]
Its smallest singular value is \(9/70\) and the transverse singular
values are both \(\sqrt{10}/16\).

These joint data contain more than the middle probabilities and
the sign-averaged terminal conditional state. The first collision
can be matched by applying just its reduced Gibbs-ancilla channel
to \(S\) with a fixed classical label, so the exact
preparation-dependent \(M\) law can be matched. The second reduced
Gibbs-ancilla channel sends a fresh \(\tau\) to \(\tau\).
Meanwhile on the quantum side sign-averaging gives
\(\tau\otimes\tau\) before the break and an independent Gibbs
environment conditional on each flag, after averaging with its actual
weights. Thus the same comparator matches the terminal state
conditional on the flag after averaging signs, as well as the
preparation-to-middle statistics. It does not match the full
preparation-to-terminal dependence.

\section{Classical rank and robust inference from full data}

For fixed \(m=0\) and any input with nonzero branch probability,
denote the comparator posterior weights of its internal labels by
\(u_f(i,a)\). After the physical fresh preparation, conditional on
label \(f\) the final qubit state is some fixed \(\chi_{f,0}\), independent
of \(i,a,j\). This follows regardless of earlier system--memory
correlations, since the break discards the original system. Access
to \(m\) changes those states but does not multiply the number of
states at fixed flag. Thus
\[
 D_{\rm C}[i,j]=\tfrac12\sum_f(u_f(i,+)-u_f(i,-))
                         \Tr(\sigma_j\chi_{f,0}).
\]
The coefficients sum to zero in every row. Eliminating one term
by subtracting its state expectation factors the matrix through
\(k-1\) directions. Thus its rank is at most \(k-1\). The argument
does not imply the same rank after averaging over a flag passed
to the second instrument.

For any stratum with quantum branch weight \(g>0\), absent comparator
branch already costs at least \(g\) in the joint TV. Otherwise let
\(v=P_{\rm C}(B=+1\mid M=0)\), and write \(L=\{M=0,B=+1\}\) and
\(N=\{M=0,B=-1\}\). Direct subtraction gives
\[
 g[P_{\rm Q}(B=+1\mid M=0)-v]
  =(1-v)[P_{\rm Q}(L)-P_{\rm C}(L)]
      -v[P_{\rm Q}(N)-P_{\rm C}(N)] .
\]
Each event error is at most \(\delta\); hence the conditional
probability error is at most \(\delta/g\), even if the comparator
does not match \(g\). The corresponding contrast row entry has error
at most \(\delta(1/g_{i,+}+1/g_{i,-})\): the factors 2 for the
means and \(1/2\) for their half-difference cancel.
From the table all rows have coefficient at most \(96/35\).
If any required branch is absent then \(\delta\ge5/8\) and there is
nothing to prove. Otherwise the matrix error has operator norm
at most its Frobenius norm, at most \(288\delta/35\).
Since \(D_{\rm C}\) has a unit null vector for \(k\le3\), (2) bounds
the matrix error below by \(9/70\). This gives (1).
For two axes the branch weight is constantly \(3/4\), the row
coefficient is \(8/3\), and the two-by-two error norm is at most
\(16\delta/3\). The analogous null-vector bound is \(\sqrt{10}/16\),
proving the stated two-axis result.

\section{An alphabet-independent obstruction in the same data}

Dimension counting is not needed for the strongest test of this
fixed experiment. Use the \emph{unnormalized} branch map
\(\Phi_0\) obtained by multiplying the final conditional state by its
actual flag probability. For any physically admissible classical
comparator, \(\Phi_0^{\rm C}(\rho)=\sum_f
\Tr(E_f\rho)\chi_{f,0}\) for positive effects \(E_f\).
Indeed \(E_f\) is obtained by taking the adjoint of the first
subchannel for \(f\) on the fixed middle effect, after averaging the
initial classical label. The independent fresh system removes every
dependence other than the branch and \(f\). Thus the branch has
separable Choi matrix \(\sum_f E_f^\top\otimes\chi_{f,0}\);
its input partial transpose is positive for \emph{every} finite
classical alphabet. The recorded joint data, not normalized alone,
determine this map on the six spanning inputs: flag weights give
traces, and the three binary mean numerators give the remaining
Pauli coefficients.

Use the unnormalized Choi convention
\(J_{\Phi_0}=\sum_{j,k}|j\rangle\langle k|\otimes
\Phi_0(|j\rangle\langle k|)\), with input first. From the same
two swaps in this basis, its quantum value is
\[
 \frac1{64}\begin{pmatrix}
 45&0&0&6+18i\\
 0&11&0&0\\
 0&0&9&0\\
 6-18i&0&0&15
 \end{pmatrix}.
\]
The block on \(01,10\) of the input partial transpose has
eigenvalues \(-9/64,29/64\). For a convenient robust witness use
the equal-weight phase-aligned vector on that block with relative
phase chosen to give a negative off-diagonal contribution. If
\(c=[\Phi_0(|0\rangle\langle1|)]_{01}\) and \(\theta=\arg(6+18i)\),
its quantum expectation is \(w_{\rm Q}=(5-3\sqrt{10})/32\).
For any comparator the same linear functional is
\[
 w_{\rm C}=\tfrac12\big([\Phi_0^{\rm C}(|0\rangle\langle0|)]_{11}
                  +[\Phi_0^{\rm C}(|1\rangle\langle1|)]_{00}\big)
            -\Re(e^{-i\theta}c_{\rm C})\ \ge 0 .
\]
One need not physically prepare \(|1\rangle\) or measure any Bell
projector. The first diagonal is an actual event for \(\rho_{Z,+}\),
and the second is a reconstructed event via
\(|1\rangle\langle1|=2\rho_{Z,-}-\rho_{Z,+}\).
Each actual event probability differs between hypotheses by at most
\(\delta\), so their half sum differs by at most \(2\delta\).
For the off-diagonal term, use
\(|0\rangle\langle1|=(X+iY)/2\) and
\(\sigma_i=2(\rho_{i,+}-\rho_{i,-})\).
Each unnormalized flag-zero binary mean is a difference of
two joint cells and changes by at most \(2\delta\). Consequently the
real and imaginary parts of \(c\) change by at most \(4\delta\)
each. Since \(\cos\theta=1/\sqrt{10}\) and
\(\sin\theta=3/\sqrt{10}\), combining the estimates yields
\[
 \delta\ \ge\ \frac{3\sqrt{10}-5}{32(2+16/\sqrt{10})}
               =0.019861274\ldots
\]
for the same maximum joint-stratum TV, with no conditioning
denominators and no missing-flag exception. This excludes all
fixed no-leak classical instruments of the given kind, including
when a fixed flag is supplied after the break. It does not
address a device handed otherwise unavailable preparation labels,
an alternative experiment with untrusted preparations, or the
optimal distance from the full classical class.

\section{Calibration scope}

A total experimental and comparator-fitting error strictly below
the desired certified bound in the same metric preserves exclusion by the
triangle inequality. For example, separate certificates of \(0.002\)
in trace distance for each of the prepared, retained initial, and
fresh states, in absolute angle for each of two partial swaps, and
in effect operator norm for each of the two binary measurements sum
to a sufficient apparatus error \(0.014\). This uses a telescoping
replacement of the operations on full flagged states, trace-distance
contraction, and \(\|e^{-i\theta W}-e^{-i\tilde\theta W}\|
\le|\theta-\tilde\theta|\). A binary effect error costs at most
its operator norm in the flagged instrument: the middle outputs
on the retained system have blocks of opposite sign whose trace
norm is bounded by effect norm via testing against bounded retained
observables. The protocol requires independent fresh preparation
and no extra record or setting leak; it is not certified by checking
marginal error bars alone. The hypothetical \(0.014\) budget leaves \(0.001625\) against the
rank-only three-state threshold, or about \(0.00586\) using the
alphabet-independent witness. We infer
no hardware performance or sample size.

\section{How much flag corruption erases the certificate?}
Keep the collision, preparations, terminal axes and causal break
fixed. The actual middle energy outcome is flipped independently with
known probability \(\xi\in[0,1/2]\). Only the resulting flag \(n\)
is recorded and optionally available to the second operation. In
particular the original flag and any realization of the flip are
inaccessible. The quantum collision continues not to use the flag.
The classical comparator retains the same arbitrary fixed conditional
CP instruments, not a thermodynamically restricted subclass.

\begin{theorem}\label{th:corrupt}
With access to the recorded flag permitted, every finite classical
comparator is excluded by the noiseless joint data if and only if
\[
 \xi<\xi_*=\frac{207-6\sqrt{139}}{290}.
\]
At and above \(\xi_*\), a single common first instrument and fixed
second replacement channels attain exact equality of the full joint
data. No retained label need reveal the true outcome. If even access
to the recorded flag is forbidden, exact exclusion instead holds for
every \(\xi<1/2\).
\end{theorem}

\paragraph{True and corrupted maps.}
Use an unnormalized Choi matrix with input index first, ordered
\(00,01,10,11\). Write \(X(a,b,c,d;\ell)\) for the Hermitian matrix
with that diagonal and only the \(00,11\) off-diagonal entry
\(\ell\) and its adjoint. In this notation the true maps \(\Theta_m\)
of the two swaps have
\[
 64J(\Theta_0)=X(45,11,9,15;6+18i),\qquad
 64J(\Theta_1)=X(7,1,27,13;6-2i).
\]
Indeed for Gibbs weights \(t_e\) the amplitudes from input system to
retained environment on the true branch \(m\) are
\(\sqrt{t_e/2}(|e\rangle\langle m|-i\delta_{me}I)\).
The second, fresh-system collision is the sum of the two such maps
on the retained qubit. Composing yields the stated coefficients and
true trace effects \(A_0=\mathrm{diag}(7/8,3/8)\),
\(A_1=\mathrm{diag}(1/8,5/8)\). The two observed maps \(\Psi_n\)
are the binary mixtures of these true maps.
For the two middle diagonal entries \(B_n,C_n\) and the coherence
\(\ell_n\) of their unscaled Choi matrices,
\[
 \begin{array}{c|ccc}
 n &64B_n&64C_n&64\ell_n\\ \hline
 0&11-10\xi&9+18\xi&6+i(18-20\xi)\\
 1&1+10\xi&27-18\xi&6+i(-2+20\xi)
 \end{array}
\]
An allowed classical recorded-branch map has the form
\(\Xi_n(\rho)=\sum_f\operatorname{Tr}(G_{nf}\rho)\chi_{fn}\),
with positive observed effects \(G_{nf}\) from the common first
instrument and density matrices \(\chi_{fn}\). Its input partial
transpose Choi matrix is positive. Complete six-preparation,
three-axis joint data determine both maps by linearity, including
the unnormalized branch weights.
For the two physical observed maps the potentially negative
\(01,10\) minors, multiplied by \(4096\), are
\[
 f_0=-261+828\xi-580\xi^2,\qquad
 f_1=-13+332\xi-580\xi^2.
\]
Their smaller roots are \((207-6\sqrt{139})/290\) and
\((83-6\sqrt{139})/290\); their larger roots exceed \(1/2\).
This proves exclusion below \(\xi_*\). Nonnegativity of the
minors alone would not prove the required common-instrument
realization.

\paragraph{One physical construction for both branches.}
Start with group effects \(\mathrm{diag}(a_g,b_g)=A_g\),
\(g=0,1\), and group-to-record probabilities \(w_{ng}\)
equal to \(1-\xi\) for \(n=g\) and \(\xi\) otherwise.
For a shared fraction \(\alpha\) the four quarter-circle labels
\(\theta_l=l\pi/2\) in each group have effects
\[
  \frac{\alpha}{4}
  \begin{pmatrix} a_g&\sqrt{a_g b_g}e^{-i\theta_l}\\
    \sqrt{a_g b_g}e^{i\theta_l}&b_g\end{pmatrix}.
\]
The two residual group effects are the corresponding basis effects
with weights \((1-\alpha)a_g,(1-\alpha)b_g\).
Their sum over all labels is \(I\). For the moment prepare old \(S\)
in energy \(g\) after the first POVM. The true energy measurement
and independent flip then give precisely \(w_{ng}\).
The second replacement state on a quarter-circle label has
population \(u_{ng}\) and off-diagonal
\(h_{ng}e^{i\psi_n-i\theta_l}\), where
\(0\le h_{ng}\le\sqrt{u_{ng}(1-u_{ng})}\). Basis labels output their
basis state. Phase summation cancels the first and second
nonconstant harmonics and gives
\[
 B_n=\alpha\sum_g w_{ng}a_g(1-u_{ng}),\quad
 C_n=\alpha\sum_g w_{ng}b_g u_{ng},\quad
 \ell_n=\alpha e^{i\psi_n}\sum_g w_{ng}\sqrt{a_gb_g}h_{ng}.
 \tag{F1}
\]
Together with the fixed trace effects these specify the entire
X-shaped map. For \(n=0\) let \(r=B_0/C_0\), choose
\(u_{0g}=a_g/(a_g+rb_g)\), and fix
\(\alpha=C_0/\sum_gw_{0g}b_gu_{0g}\). This fits both diagonal
entries, and its coherence capacity is exactly \(\sqrt{B_0C_0}\):
the two cross-diagonal contributions are in the same fixed ratio
in each group. The phase and the common reduction of
\(h_{0g}/\sqrt{u_{0g}(1-u_{0g})}\) now fit \(\ell_0\),
including saturation at the boundary.

For the second branch solve the two diagonal equations of (F1)
with the same \(\alpha\). Direct substitution gives
\[
 \alpha=\frac{2(2-\xi)(1+\xi)}{6\xi^2-8\xi+7},\quad
 u_{10}=\frac{42\xi^2-71\xi+4}{32\xi(\xi-2)},\quad
 u_{11}=-\frac{3(6\xi^2-23\xi+13)}{32(\xi-1)(\xi+1)} .
\]
On \([15/32,1/2]\), the first fraction is between \(49/50\)
and \(1\), strictly below \(1\) before \(1/2\);
\(1/2\le u_{10}\le7/8\) and \(3/8\le u_{11}\le1/2\).
For example \(1-\alpha=(2\xi-1)(4\xi-3)/(6\xi^2-8\xi+7)\),
and the other bounds follow by multiplying their negative
denominators and factoring the endpoint polynomials.
This interval contains \([\xi_*,1/2]\). In units \(64\) the
second coherence capacity is at least
\((49/50)\sqrt3(5+2\xi)\ge(49/50)\sqrt3(95/16)>10\),
whereas \(64|\ell_1|\le10\). Thus a common reduction and chosen
phase fit this branch strictly inside its available capacity.

\paragraph{No deterministic true-flag copy.}
For any fixed \(\xi\in[\xi_*,1/2)\) replace the old system's
definite energy by the diagonal mixture
\((1-\epsilon)|g\rangle\langle g|+
\epsilon|1-g\rangle\langle1-g|\). Its realization is not retained.
The effective group flip is \(Q=\xi+\epsilon(1-2\xi)\); the
actual apparatus flip is still \(\xi\). Use group effects
\(A'_g=(A_g-\epsilon I)/(1-2\epsilon)\), so the true effects
are unchanged after the energy measurement. Substitute their
diagonals and the weights at \(Q\) in (F1), leaving the target
entries at the actual \(\xi\). The same branch-0 formula still
saturates the capacity \(\sqrt{B_0C_0}\) identically. Since
\(\alpha<1\), the populations are interior, the branch-1 linear
system is nonsingular, and its capacity inequality has strict
slack at zero \(\epsilon\), all these constraints persist for a
small strictly positive \(\epsilon\). This is true even at
\(\xi=\xi_*\), where only the exact branch-0 capacity is tight.
Both true outcomes now remain possible given every retained
label. At the fair-flip endpoint the observed maps coincide.
Use the unperturbed effects with \(\alpha=1\) and identical
second readouts, \(u_{n0}=7/8,u_{n1}=3/8\). The fairness makes
\(n\) independent of the outcome; one may prepare old \(S\) in
a fixed mixed state. Even if the true \(A_m\) are additionally
prescribed, the perturbed effects and positive-\(\epsilon\)
preparation work there by solving the same diagonal equations
with \(\alpha=1\), using the strict second capacity margin.
This proves equality with an actual common instrument using at
most twelve persistent labels (a fixed ready symbol can be added
if the two uses must share a transition rule).
If the second operation cannot use \(n\), the maps must be
classical flip mixtures of two separable true maps. Inverting
the known nonsingular mixing matrix for \(\xi<1/2\) would force
those to be \(\Theta_0,\Theta_1\), which have negative minors.
The fair endpoint construction does not require the flag at all.

\section{Trial cost just below the corrupted-flag threshold}
Let \(\xi=\xi_*-d\) with calibrated \(d>0\) tending to zero.
For independent reset trials and two fixed error caps with sum
strictly below one, the optimal deterministic hard trial count,
uniform against the stipulated finite classical instruments, is
\(\Theta(d^{-2})\). The upper bound uses a fixed sampling design;
the lower bound allows choices based on all previous outcomes.

To prove the upper bound, set \(S_*=B_0(\xi_*)+C_0(\xi_*)\),
and use the normalized null vector of the threshold PT block
with components \((\sqrt{C_0},-e^{i\varphi}\sqrt{B_0})/\sqrt{S_*}\)
in coordinates \(01,10\), \(\varphi=\arg\ell_0(\xi_*)\), and
all unsubscripted-in-\(\xi\) entries evaluated at \(\xi_*\).
Its quadratic form is nonnegative for every admissible classical
map. The quantum form is affine with exact value \(-k d\),
where \(k=f_0'(\xi_*)/(4096S_*)>0\).
To see that the witness is observable without new controls, write
\(z_{a,b}=P(0,b\mid Z,a,Z)\) and \(D_i v_j\) for the
preparation-sign difference of the unnormalized moments
\(P(0,+)-P(0,-)\). The three needed matrix entries are
\[
 B=z_{+,-},\quad C=2z_{-,+}-z_{+,+},\qquad
 \ell=\tfrac12[D_Xv_X+D_Yv_Y+i(D_Yv_X-D_Xv_Y)].
\]
These identities follow from
\(E_{00}=\rho_{Z,+}\), \(E_{11}=2\rho_{Z,-}-\rho_{Z,+}\), and
\(E_{01}=\rho_{X,+}-\rho_{X,-}+i(\rho_{Y,+}-\rho_{Y,-})\).
Sampling the 18 strata uniformly gives an unbiased bounded score
for that fixed linear combination (weight each event coefficient
by 18). Threshold its average at \(-kd/2\); the bounded variance
and Chebyshev's inequality give the required \(O(d^{-2})\)
uniform count without conditioning on seeing flag zero.

For the converse choose one sufficiently small fixed positive
\(\epsilon\) so that the repaired instrument at \(\xi_*\) has
all the strict inequalities described above; continuity keeps
them for \(\xi=\xi_*-d\) for small \(d\). Fit both branch diagonals
and the entire second branch using (F1) at the new \(\xi\).
Clip only the first coherence to its attainable magnitude
\(\sqrt{B_0C_0}\) with the target phase. The one changed entry
has discrepancy
\[
 |\ell_0|-\sqrt{B_0C_0}
   =\frac{24\sqrt{139}\,d+580d^2}
           {4096(|\ell_0|+\sqrt{B_0C_0})}=O(d).
\]
All metadata of the physical protocol and the actual calibrated
flip remain unchanged. Every ideal joint cell has probability
at least \(1/64\): for Z inputs this follows directly from the
two displayed true Choi diagonals; for transverse inputs the
Gibbs-centered diagonal and \(|\rho_{01}|=1/4\) give the bound
even after the coherence term. Binary flip mixtures preserve
it. Hence the constructed classical cells also have a fixed
positive lower bound for small \(d\), while every cell differs by
\(O(d)\). The one-shot relative entropy in every allowed stratum
is \(O(d^2)\), by the chi-squared bound. The transcript chain
rule adds only these conditional contributions: the policy's
setting kernel given history is the same under both hypotheses.
Pinsker's inequality and the fixed error sum strictly below
one force \(\Omega(d^{-2})\) shots. This count is an order within
the trusted apparatus and calibrated corruption model, not a
leading constant, a detector warranty, or a hardware result.

\section*{Author and AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Data and code availability}
The ideal collision model is completely specified in the text. The accompanying archive preserves its supplied check script. No experimental dataset is asserted.


\begin{thebibliography}{9}
\bibitem{pollock} F. A. Pollock, C. Rodr\'iguez-Rosario, T. Frauenheim,
M. Paternostro, and K. Modi, Operational Markov condition for quantum
processes, Phys. Rev. Lett. 120, 040405 (2018).
\href{https://doi.org/10.1103/PhysRevLett.120.040405}{DOI:10.1103/PhysRevLett.120.040405}.
\bibitem{taranto} P. Taranto, M. T. Quintino, M. Murao, and S. Milz,
Characterising the hierarchy of multi-time quantum processes with classical
memory, Quantum 8, 1328 (2024).
\href{https://quantum-journal.org/papers/q-2024-05-02-1328/}{Publisher}.
\bibitem{dimension} L. B. Vieira, S. Milz, G. Vitagliano, and C. Budroni, Witnessing environment dimension through temporal correlations,
Quantum 8, 1224 (2024).
\href{https://quantum-journal.org/papers/q-2024-01-10-1224/}{Publisher}.
\bibitem{beyer} K. Beyer et al., Observation of genuine multi-time quantum memory,
\href{https://arxiv.org/abs/2611.17268}{arXiv:2611.17268}.
\end{thebibliography}
\end{document}